\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[letterpaper,margin=1.25in]{geometry}
\usepackage{xcolor}
\usepackage[backref]{hyperref}
\usepackage{aliascnt}
\usepackage{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newcommand{\sharedtheorem}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{corollary}{Corollary}
\sharedtheorem{conjecture}{Conjecture}
\theoremstyle{definition}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}

\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\T}{\mathbb{T}}

\newcommand{\OO}{\mathcal{O}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\tor}{\mathrm{tors}}
\newcommand{\diamondop}[1]{\langle #1 \rangle}
\def\torz#1{\mathbb Z /#1 \mathbb Z}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Spf}{Spf}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Ver}{Ver}
\DeclareMathOperator{\divisor}{div}

\newcommand{\coderev}{0b1ad1c7fc5536eca2f899cf0603d285028cab95}
\newcommand{\gitlink}[2]{\href{https://github.com/F-Najman/J1_p_tors/blob/\coderev/#1}{#2}}
\newcommand{\github}[2]{[\href{https://github.com/F-Najman/J1_p_tors/blob/\coderev/#1}{\texttt{\detokenize{#1}}}, #2]}

\title[Rational torsion of $J_1(p)$]{The rational torsion of $J_1(p)$ is generated by differences of rational cusps}

\author{Filip Najman}
\address{University of Zagreb, Bijeni\v{c}ka Cesta 30, 10000 Zagreb, Croatia}
\email{fnajman@math.hr}


\thanks{The author was supported by the Croatian Science Foundation under the project no.\ IP-2022-10-5008, by the project ``Implementation of cutting-edge research and its application as part of the Scientific Center of Excellence for Quantum and Complex Systems, and Representations of Lie Algebras'', PK.1.1.10.0004, co-financed by the European Union through the European Regional Development Fund -- Competitiveness and Cohesion Programme 2021--2027, and by the European Union -- NextGenerationEU through the National Recovery and Resilience Plan 2021--2026, via an institutional grant of the University of Zagreb Faculty of Science, IK IA 1.1.3, Impact4Math.}

\begin{document}
\begin{abstract}
Let $p\geq 5$ be a prime. Conrad, Edixhoven and Stein conjectured that the rational torsion subgroup of the Jacobian $J_1(p)$ of the modular curve $X_1(p)$ is generated by the differences of the rational cusps of $X_1(p)$. Ohta proved the conjecture up to $2$-primary torsion, and it has been verified computationally for all $p\leq 157$. We prove the conjecture for all primes $p$. The main new ingredient is the injectivity of the reduction map $J_1(N)(\Q)_\tor\to J_1(N)(\F_2)$, which we prove for every odd integer $N\geq5$ using the unbounded denominators theorem of Calegari, Dimitrov and Tang. For $N=p$ this allows us to extend Ohta's method to the prime $2$.
\end{abstract}
\maketitle

\section{Introduction}

Let $p$ be a prime and let $J_0(p)$ and $J_1(p)$ be the Jacobians of the modular curves $X_0(p)$ and $X_1(p)$. By the Manin-Drinfeld theorem \cite{Drinfeld73,Manin72}, the classes of divisors of degree $0$ supported on the cusps of a modular curve are torsion points of its Jacobian. Ogg \cite{Ogg73} showed that the class of $(0)-(\infty)$ generates a subgroup of $J_0(p)(\Q)$ of order $n$, the numerator of $(p-1)/12$, and conjectured \cite{Ogg75} that this subgroup is all of $J_0(p)(\Q)_\tor$. Mazur \cite{Mazur77} proved Ogg's conjecture, as a part of his study of the Eisenstein ideal.

For $J_1(p)$ the corresponding statement was conjectured by Conrad, Edixhoven and Stein. We use the model of $X_1(p)$ over $\Q$ whose non-cuspidal points parametrize pairs $(E,P)$ consisting of an elliptic curve $E$ and a point $P\in E$ of order $p$ (see \Cref{sec:notation}). Exactly $(p-1)/2$ of the $p-1$ cusps of $X_1(p)$ are defined over $\Q$. We denote by $C_1(p)$ the subgroup of $J_1(p)(\Q)$ generated by the classes of the differences of these cusps, and call it the \textit{rational cuspidal subgroup}.

\begin{conjecture}[{\cite[Conjecture 6.2.2]{CES}}]\label{conj:CES}
Let $p\geq 5$ be a prime. Then $J_1(p)(\Q)_\tor=C_1(p)$.
\end{conjecture}

The order of $C_1(p)$ was computed by Kubert and Lang \cite[Chapter 6, Theorem 3.4]{KubertLang}, following Klimek:
\begin{equation}\label{eq:cp}
|C_1(p)|=|c(p)|,\qquad\text{where}\qquad c(p):=p\prod_{\chi}\frac{B_{2,\chi}}{4},
\end{equation}
$\chi$ runs through the nontrivial even Dirichlet characters modulo $p$, and $B_{2,\chi}$ is the second generalized Bernoulli number of $\chi$ (see also \cite[Section 6.2.3]{CES} and \cite[(3.2.3)]{Ohta13}). Hence \Cref{conj:CES} is equivalent to the equality $|J_1(p)(\Q)_\tor|=|c(p)|$.

Ogg \cite{Ogg73} showed that $J_1(13)(\Q)\simeq\torz{19}$. Conrad, Edixhoven and Stein computed an upper bound for $|J_1(p)(\Q)_\tor|$ for all primes $p\leq 157$ and found that it is equal to $|c(p)|$ for all of them except $p\in\{29,97,101,109,113\}$ \cite[Section 6.2.3 and Table 1]{CES}, proving \Cref{conj:CES} for the other primes $p\leq 157$. Derickx, Kamienny, Stein and Stoll proved the conjecture for $p=29$ \cite[Theorem 3.2]{DKSS}, and De Leo and Stoll for $p\in\{97,101,109,113\}$ \cite[Theorem 1.3]{DeLeoStoll}, so the conjecture is known for all $p\leq 157$. De Leo and Stoll also determined the structure of $J_1(p)(\Q)_\tor$ for all $p\leq 113$ \cite[Table 4.5]{DeLeoStoll}.

Kamienny \cite{Kamienny05} showed that if a prime $\ell\geq 5$ divides the order of the rational torsion subgroup of the quotient of $J_1(p)$ by the image of $J_0(p)$, then $\ell$ divides $c(p)$. Ohta \cite[Theorem I]{Ohta13} proved \Cref{conj:CES} up to $2$-primary torsion: for every odd prime $\ell$ (including $\ell=p$) he showed that
$$J_1(p)(\Q)[\ell^\infty]=C_1(p)[\ell^\infty].$$
His proof follows Mazur's approach through the Eisenstein ideal: he shows that a certain Eisenstein ideal of the $\ell$-adic Hecke algebra annihilates $J_1(p)(\Q)[\ell^\infty]$ and that its index is the $\ell$-part of $c(p)$. The $2$-primary part remained open. Ohta remarks that his proof that the Eisenstein ideal annihilates $J_1(p)(\Q)[\ell^\infty]$ also works for $\ell=2$, except for the element $T_2-1-2\diamondop{2}$, and that this is ``the only (but serious) obstacle'' to the annihilation at $2$ \cite[Remark 3.1.4]{Ohta13}.

In this paper we prove \Cref{conj:CES}.

\begin{theorem}\label{main_theorem}
Let $p\geq 5$ be a prime. Then $J_1(p)(\Q)_\tor=C_1(p)$. In particular $|J_1(p)(\Q)_\tor|=|c(p)|$.
\end{theorem}

By Ohta's theorem, \Cref{main_theorem} is equivalent to the equality
$$J_1(p)(\Q)[2^\infty]=C_1(p)[2^\infty],$$
which we prove in \Cref{sec:proof}. We also show that $J_1(p)(\Q)[2^\infty]$ is isomorphic, as a module over the $2$-adic Hecke algebra, to the quotient of this algebra by the Eisenstein ideal (\Cref{cor:hecke_module}), which is the analogue at $2$ of \cite[Proposition 3.2.7]{Ohta13}.

The main new ingredient is the following theorem, which we prove in \Cref{sec:inj}. Unlike \Cref{main_theorem}, it holds at every odd level.

\begin{theorem}\label{thm:inj}
Let $N\geq 5$ be an odd integer. Then the reduction map $J_1(N)(\Q)_\tor\to J_1(N)(\F_2)$ is injective.
\end{theorem}

Here $J_1(N)$ is the Jacobian of the modular curve $X_1(N)$ (see \Cref{sec:notation}). As $N$ is odd, $J_1(N)$ has good reduction at $2$, so the reduction map is defined. For every odd prime $\ell\nmid N$ the reduction map $J_1(N)(\Q)_\tor\to J_1(N)(\F_\ell)$ is injective (see \cite[Section 6.1.1]{CES}), so \Cref{thm:inj} shows that $J_1(N)(\Q)_\tor$ injects into $J_1(N)(\F_\ell)$ for every prime $\ell\nmid N$. In the proof of \Cref{main_theorem} we only use the case $N=p$. For the primes $p$ for which $J_1(p)(\Q)$ is finite, this case was proved by Derickx, Kamienny, Stein and Stoll \cite[Proposition 3.4]{DKSS}, by an explicit computation for $p\in\{17,29,31,41\}$. For an odd prime $\ell\neq p$, the statement that $J_1(p)(\Q)[\ell^\infty]$ injects into $J_1(p)(\F_\ell)$ also follows from a theorem of Raynaud \cite[Th\'eor\`eme 3.3.3]{Raynaud74}, and this is what Ohta uses at $\ell$ (see \cite[proof of Lemma 3.1.3 and Section 3.2]{Ohta13}). Raynaud's theorem does not apply when $\ell=2$, and the analogue of \Cref{thm:inj} for $J_0(N)$ is false. For example, $J_0(17)(\Q)\simeq\torz{4}$, and the reduction modulo $2$ of a generator has order $2$ \cite[Remark after Proposition 3.4]{DKSS}. Similarly, $J_0(15)(\Q)\simeq\torz2\times\torz4$ has order $8$, while $\#J_0(15)(\F_2)=4$. In contrast, $X_1(15)$ is the elliptic curve with Cremona label 15a8, and the reduction map $J_1(15)(\Q)\to J_1(15)(\F_2)$ is an isomorphism of groups of order $4$ (see \Cref{sec:numerics}).

The proof of \Cref{thm:inj} goes as follows. Suppose that $P\in J_1(N)(\Q)$ is a point of order $2$ that reduces to $0$ modulo $2$. Then the schematic closure of $\{0,P\}$ in the N\'eron model of $J_1(N)$ over $\Z_2$ is isomorphic to $\mu_2$, and from this we obtain an isogeny $\varphi\colon A\to J_1(N)$ of degree $2$ that extends to an \'etale morphism of N\'eron models over $\Z_\ell$ for every prime $\ell$, including $\ell=2$ (\Cref{lem:isogeny}). Pulling $\varphi$ back along an Abel-Jacobi map based at a rational cusp gives a geometrically connected finite \'etale double cover $W$ of the modular curve, with a rational point $w$ above that cusp. Using a smooth model of the modular curve over $\Z$ near the cusp and the N\'eron mapping property, we show that every function on $W$ that is integral over $\Z[j]$ has a $q$-expansion at $w$ with coefficients in $\Z$ (\Cref{lem:integral}). The theorem of Calegari, Dimitrov and Tang \cite[Theorem 1.0.1]{CDT} then shows that the subgroup of index $2$ of $\Gamma_1(N)$ (up to $\pm1$) that corresponds to $W$ is a congruence subgroup. As $W$ is unramified over the modular curve, this subgroup has the same cusp widths as $\Gamma_1(N)$, so by Wohlfahrt's theorem \cite[Theorem 2]{Wohlfahrt64} it contains $\Gamma(N)$. This is impossible, as $\Gamma(N)$ has odd index $N$ in $\Gamma_1(N)$. For $J_0(N)$ the argument breaks down exactly at this last step (see \Cref{rem:J0}).

Our argument is an adaptation of the argument of Chi, Liu and Nie in their recent work on the Manin constant \cite[Section 4]{CLN}. They use \cite[Theorem 1.0.1]{CDT} and Wohlfahrt's theorem to show that the lift of a modular parametrization of an elliptic curve through an isogeny is modular, provided that its $q$-expansion has bounded denominators, and they indicate how to extend their method to abelian varieties \cite[Remark 4.8]{CLN}. In our setting the integrality of $q$-expansions comes from the fact that $\varphi$ extends to an \'etale morphism over every $\Z_\ell$. This is the only place where we use that $P$ reduces to $0$ modulo $2$.

With \Cref{thm:inj} at hand, Ohta's proof for odd primes \cite[Sections 2, 3.1 and 3.2]{Ohta13} can be carried out at the prime $2$. \Cref{thm:inj} and the Eichler-Shimura relation show that $T_2-1-2\diamondop{2}$ annihilates $J_1(p)(\Q)[2^\infty]$ (\Cref{lem:annihilation}), and \Cref{thm:inj} also replaces Raynaud's theorem in the counting argument of \cite[Section 3.2]{Ohta13}. Ohta's computation of the index of the Eisenstein ideal \cite[Theorem 2.4.2]{Ohta13} uses that the residue characteristic is odd only to see that the constant terms $-B_{2,\chi}/4$ of certain Eisenstein series are integral (in two places). We remove this restriction by writing $B_{2,\chi}/4$ as a linear combination of the values of $\chi$ with $2$-integral coefficients (\Cref{lem:bernoulli}). Finally, Ohta's multiplicity one result \cite[Lemma 3.2.6]{Ohta13} is stated for odd residue characteristic. We prove it in characteristic $2$ along the same lines (\Cref{lem:mult_one}), using Cartier duality instead of the isomorphism of Cartier and Serre, so that the compatibility with the Hecke operator $T_2$ is clear.

The proofs in this paper do not use computer calculations. In \Cref{sec:numerics} we describe some computations, for $p\leq 139$ and for $N=15$, that are consistent with \Cref{thm:inj} and \Cref{main_theorem}. As \Cref{conj:CES} was already known for $p\leq 157$, they only test the intermediate statements and our conventions. The code for these computations, together with the logs of our runs, can be found at
\begin{center}
\url{https://github.com/F-Najman/J1_p_tors}
\end{center}
In the digital form of this article, the words reporting a computation, such as ``we \gitlink{orders.m}{compute}'', are hyperlinks to the script that carries it out, at the revision
\begin{center}
\path{0b1ad1c7fc5536eca2f899cf0603d285028cab95}
\end{center}
of the repository. Each claim of \Cref{sec:numerics} is labelled in the code by a comment such as \texttt{// Claim 1}, is checked there by an \texttt{assert} statement, and is confirmed in the log by the line \texttt{Claim 1 successfully verified}. The file \texttt{README.md} lists, for each claim, the script and the log.

We fix our conventions in \Cref{sec:notation}. We prove \Cref{thm:inj} in \Cref{sec:inj}, compute the index of the Eisenstein ideal at $2$ in \Cref{sec:index}, and prove \Cref{main_theorem} in \Cref{sec:proof}.

\subsection*{AI disclosure and comments}
AI models were extensively used in the work leading to this paper. OpenAI's GPT-6.2 Astra produced the first version of the proof. Anthropic's Claude Opus 5.5 and Fable 5.2 reviewed that version, ran the computations of \Cref{sec:numerics}, and wrote the draft of the present manuscript, which differs from the first version mainly in the proof of \Cref{thm:inj} and in the details given in \Cref{sec:index,sec:proof}.

\section{Conventions and notation}\label{sec:notation}

For an abelian group $M$ and an integer $n$, we denote by $M[n]$ the kernel of multiplication by $n$ and by $M[2^\infty]$ the $2$-primary part of $M$. For an abelian variety $A$ over $\Q$ and a prime $\ell$, we denote by $\cA_\ell$ the N\'eron model of $A_{\Q_\ell}$ over $\Z_\ell$. By the N\'eron mapping property, every morphism from a smooth $\Z_\ell$-scheme $\cU$ to $\cA_\ell$ is determined by its generic fibre, and every morphism $\cU_{\Q_\ell}\to A_{\Q_\ell}$ extends to a morphism $\cU\to\cA_\ell$ \cite[Section 1.2]{BLR}. In particular, homomorphisms of abelian varieties extend to homomorphisms of their N\'eron models. If $A$ has good reduction at $\ell$, then $\cA_\ell$ is an abelian scheme \cite[Section 1.2]{BLR}, and we denote by $A(\F_\ell)$ the group of $\F_\ell$-points of its special fibre and by $A(\Q)\to A(\F_\ell)$ the reduction map.

Let $N\geq 5$ be an integer. We use the models of modular curves over $\Q$ of \cite{CES} and \cite{Ohta13}. The curve $X_1(N)$ is the smooth projective curve over $\Q$ that contains, as a dense open subscheme, the coarse moduli scheme of pairs $(E,P)$ of an elliptic curve $E$ and a point $P\in E$ of order $N$, and $J_1(N)$ is its Jacobian. By Igusa's theorem \cite[Theorem 8.6.1]{DiamondShurman}, the curve $X_1(N)$ has good reduction at every prime $\ell\nmid N$, and hence so does $J_1(N)$.

We also use the curve $X_\mu(N)$, which is defined in the same way using pairs $(E,\alpha)$ of an elliptic curve $E$ and a closed immersion $\alpha\colon\mu_N\hookrightarrow E$ of group schemes \cite[Definition 1.3]{CLN}. The curves $X_1(N)$ and $X_\mu(N)$ are isomorphic over $\Z[1/N]$, via $(E,P)\mapsto(E/\langle P\rangle,E[N]/\langle P\rangle)$, where $E[N]/\langle P\rangle$ is identified with $\mu_N$ by the Weil pairing \cite[proof of Lemma 6.1.6]{CES}. Hence the Jacobian $J_\mu(N)$ of $X_\mu(N)$ is isomorphic to $J_1(N)$ over $\Q$. Let $\infty\in X_\mu(N)(\Q)$ be the cusp given by the standard $1$-gon together with the embedding of $\mu_N$ into its smooth locus $\mathbb G_m$.

Let $\cX_\mu(N)$ be the coarse moduli scheme over $\Z$ of pairs $(E,\alpha)$, where $E$ is a generalized elliptic curve with irreducible geometric fibres and $\alpha\colon\mu_N\hookrightarrow E^{\mathrm{sm}}$ is a closed immersion of group schemes. We will use the following facts, which are stated in \cite[proof of Lemma 6.1.6]{CES} (where they are deduced from \cite{KatzMazur} and \cite{DeligneRapoport}, see \cite[Sections 9.3 and 12.3]{DiamondIm}).
\begin{enumerate}
\item[a)] The scheme $\cX_\mu(N)$ is smooth over $\Z$, and its generic fibre is an open subscheme of $X_\mu(N)$ containing $\infty$.
\item[b)] The cusp $\infty$ extends to a point $\infty\in\cX_\mu(N)(\Z)$, and the Tate curve gives an isomorphism between $\Spf\Z[[q]]$ and the formal completion of $\cX_\mu(N)$ along $\infty$. In particular, the expansion of the $j$-invariant in $q$ is the $j$-invariant of the Tate curve, $j=q^{-1}+744+196884q+\dots\in q^{-1}\Z[[q]]$.
\item[c)] The choice $\zeta_N=e^{2\pi i/N}$ identifies $X_\mu(N)(\C)$ with $\Gamma_1(N)\backslash\cH^*$, where $\cH^*$ is the union of the upper half plane $\cH$ and $\mathbb P^1(\Q)$. Under this identification the point $\infty$ is the cusp $\infty$ and the parameter $q$ of b) is $e^{2\pi i\tau}$.
\end{enumerate}
We write $\Z((q))=\Z[[q]][q^{-1}]$, and similarly for other rings of coefficients. By b), the formal completion of $X_\mu(N)$ at $\infty$ is $\Spf\Q[[q]]$, and we call the induced embedding $\Q(X_\mu(N))\hookrightarrow\Q((q))$ the \textit{$q$-expansion} at $\infty$.

Now let $p\geq 5$ be a prime. Then $X_1(p)$ is the compactified moduli space of pairs $(E,\beta)$, where $E$ is a generalized elliptic curve and $\beta\colon\torz p\hookrightarrow E^{\mathrm{sm}}$ is an embedding into its smooth locus \cite[Section 3.1]{Ohta13}, and $X_\mu(p)$ is the curve of \cite[Section 1.1]{Ohta13}. Exactly $(p-1)/2$ cusps of $X_1(p)$ are defined over $\Q$ (they are called $0$-cusps in \cite{Ohta13}), and the other $(p-1)/2$ are defined over $\Q(\zeta_p)^+$, the maximal real subfield of $\Q(\zeta_p)$. We denote by $C_1(p)$ the subgroup of $J_1(p)(\Q)$ generated by the classes of divisors of degree $0$ supported on the rational cusps (this is the group $C_0$ of \cite{Ohta13}).

Let $G=(\torz p)^\times/\{\pm1\}$. For $a\in G$ we denote by $\diamondop a$ the diamond operator, and for an integer $n\geq1$ by $T_n$ the Hecke operator ($T(n)$ in the notation of \cite{Ohta13}). For a ring $R$, let $h_2(\Gamma_1(p);R)$ be the Hecke algebra of \cite[Definition 1.2.5]{Ohta13}, i.e. the $R$-algebra of endomorphisms of $S_2(\Gamma_1(p);R)$ generated by all $T_n$ and $\diamondop a$. By \cite[Remark 1.3.8(1)]{Ohta13}, $h_2(\Gamma_1(p);R)=h_2(\Gamma_1(p);\Z)\otimes_\Z R$. We put
$$\T:=h_2(\Gamma_1(p);\Z_2)=h_2(\Gamma_1(p);\Z)\otimes_\Z\Z_2.$$
As in \cite[(3.1.1)]{Ohta13}, we let $h_2(\Gamma_1(p);\Z)$ act on $J_1(p)$ through Albanese (covariant) functoriality. These endomorphisms extend to the N\'eron models of $J_1(p)$, so they commute with the reduction maps. With this convention, for every prime $\ell\neq p$ the Eichler-Shimura relation reads
\begin{equation}\label{eq:ES}
T_\ell=\Frob_\ell+\diamondop\ell\Ver_\ell
\end{equation}
on the special fibre of the N\'eron model of $J_1(p)$ over $\Z_\ell$, where $\Frob_\ell$ and $\Ver_\ell$ are the Frobenius and the Verschiebung \cite[proof of Lemma 3.1.3]{Ohta13}.

The \textit{Eisenstein ideal} $I$ of $\T$ is the ideal generated by
$$\eta_\ell:=T_\ell-1-\ell\diamondop\ell\ \ (\ell\neq p\text{ prime}),\qquad T_p-1\qquad\text{and}\qquad \tau:=\sum_{a\in G}\diamondop a.$$
This is the ideal $I_{\infty,\Z_2}$ of \cite[Definition 2.1.12]{Ohta13}, and by \cite[Corollary 2.1.14]{Ohta13} it is generated by $\tau$ and the elements $\eta_\ell$. For a ring $R$ we denote by $I_{\infty,R}$ the ideal of $h_2(\Gamma_1(p);R)$ generated by the same elements.

For a subgroup $\Gamma\subseteq\SL_2(\Z)$ of finite index containing $-I$ and a cusp $\kappa=\sigma\infty$ with $\sigma\in\SL_2(\Z)$, the \textit{width} of $\kappa$ for $\Gamma$ is the smallest integer $m\geq1$ such that $\sigma U^m\sigma^{-1}\in\Gamma$, where $U=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$. It is the ramification index at $\kappa$ of the map $\Gamma\backslash\cH^*\to\SL_2(\Z)\backslash\cH^*$. The (Wohlfahrt) \textit{level} $L(\Gamma)$ is the least common multiple of the cusp widths of $\Gamma$ \cite[Section 4.1]{CDT}. The group $\Gamma$ is a \textit{congruence subgroup} if it contains $\Gamma(M)$ for some $M\geq1$. For a subgroup $\Gamma$ of $\SL_2(\Z)$ we denote by $\pm\Gamma$ the subgroup generated by $\Gamma$ and $-I$. Finally, $\Delta=q\prod_{n\geq1}(1-q^n)^{24}\in q\Z[[q]]$ is the discriminant modular form, of weight $12$ for $\SL_2(\Z)$, which has no zeros on $\cH$.

\section{Reduction modulo \texorpdfstring{$2$}{2} is injective}\label{sec:inj}

We first prove some lemmas about abelian varieties with a point of order $2$ in the kernel of reduction modulo $2$.

\begin{lemma}\label{lem:kernel_order2}
Let $A$ be an abelian variety over $\Q$ with good reduction at $2$. If the kernel of the reduction map $A(\Q)_\tor\to A(\F_2)$ is nontrivial, then it contains a point of order $2$.
\end{lemma}

\begin{proof}
Let $m$ be an odd integer. The group scheme $\cA_2[m]$ is finite and \'etale over $\Z_2$, so by Hensel's lemma the reduction map $\cA_2[m](\Z_2)\to\cA_2[m](\F_2)$ is injective. Hence the kernel of reduction contains no nonzero points of odd order. Let $Q$ be a nonzero point in the kernel, and write its order as $2^am$ with $m$ odd. Then $2^aQ$ lies in the kernel and has order $m$, so $m=1$, and $a\geq1$ as $Q\neq0$. The point $2^{a-1}Q$ has order $2$ and lies in the kernel.
\end{proof}

\begin{lemma}\label{lem:mu2}
Let $\cA$ be an abelian scheme over $\Z_2$, and let $P\in\cA(\Z_2)$ be a point whose generic fibre has order $2$ and whose reduction is $0\in\cA(\F_2)$. Then the schematic closure $H$ of $\{0,P_{\Q_2}\}$ in $\cA$ is a finite flat subgroup scheme of $\cA$ isomorphic to $\mu_2$.
\end{lemma}

\begin{proof}
The group scheme $\cA[2]=\Spec B$ is finite and flat over $\Z_2$, and its generic fibre contains $\{0,P_{\Q_2}\}$. Hence $H$ is a closed subscheme of $\cA[2]$, flat over $\Z_2$, and $H=\Spec R$, where $R$ is the image of $B$ in the ring of functions on $\{0,P_{\Q_2}\}$, which we identify with $\Q_2\times\Q_2$ by evaluation at $0$ and at $P$. Note that $H$ is a subgroup scheme, as the multiplication of $\cA[2]$ maps $H\times H$, which is flat over $\Z_2$ and hence the closure of its generic fibre, into $H$.

Since $0$ and $P$ are $\Z_2$-points of $\cA[2]$, we have $R\subseteq\Z_2\times\Z_2$, and $(1,1)\in R$. If $(x,y)\in R$, then $(0,y-x)=(x,y)-x(1,1)\in R$. Hence $R=\Z_2(1,1)\oplus\Z_2t$, where $t=(0,2^h)$ and $2^h\Z_2$ is the ideal of second coordinates of the elements of $R$ with first coordinate $0$. Since $0$ and $P$ have the same reduction, $x\equiv y\pmod 2$ for every $(x,y)\in R$, so $h\geq1$.

The comultiplication $\Delta\colon R\to R\otimes_{\Z_2}R$ is given by $\Delta(f)(x,y)=f(x+y)$ for $x,y\in\{0,P\}$. The function $t$ takes the value $0$ at $0$ and $2^h$ at $P$, so $\Delta(t)$ takes the values $0,2^h,2^h,0$ at $(0,0),(0,P),(P,0),(P,P)$. The function $t\otimes1+1\otimes t$ takes the values $0,2^h,2^h,2^{h+1}$, and $t\otimes t$ takes the value $2^{2h}$ at $(P,P)$ and $0$ at the other three points. It follows that
$$\Delta(t)=t\otimes1+1\otimes t-2^{1-h}\,t\otimes t.$$
As $R\otimes_{\Z_2}R$ is a free $\Z_2$-module with basis $1\otimes1$, $t\otimes1$, $1\otimes t$, $t\otimes t$, we obtain $2^{1-h}\in\Z_2$, so $h=1$. Then $x:=1-t=(1,-1)$ generates $R$ as a $\Z_2$-algebra and satisfies $x^2=1$ and $\Delta(x)=x\otimes x$. Hence $H\simeq\Spec\Z_2[x]/(x^2-1)=\mu_2$ as group schemes.
\end{proof}

\begin{lemma}\label{lem:isogeny}
Let $J$ be a principally polarized abelian variety over $\Q$ with good reduction at $2$, and let $P\in J(\Q)$ be a point of order $2$ whose reduction in $J(\F_2)$ is $0$. Then there exist an abelian variety $A$ over $\Q$ and isogenies $\varphi\colon A\to J$ and $\psi\colon J\to A$ over $\Q$ such that $\deg\varphi=2$ and $\psi\circ\varphi=[2]$, and such that for every prime $\ell$ the extension $\varphi_\ell\colon\cA_\ell\to\cJ_\ell$ of $\varphi$ to the N\'eron models over $\Z_\ell$ is \'etale.
\end{lemma}

\begin{proof}
Let $\lambda\colon J\to J^\vee$ be the principal polarization and put $P'=\lambda(P)$. Let $c\colon J^\vee\to A':=J^\vee/\langle P'\rangle$ be the quotient isogeny, let $A=(A')^\vee$, and let $\varphi\colon A\to J$ be the dual isogeny $c^\vee$, composed with the canonical isomorphism $(J^\vee)^\vee\simeq J$. Then $\deg\varphi=\deg c=2$, so $\ker\varphi\subseteq A[2]$, and hence there is an isogeny $\psi\colon J\to A$ with $\psi\circ\varphi=[2]$.

Suppose first that $\ell=2$. The varieties $J$, $J^\vee$, $A$ and $A'$ are isogenous, so they all have good reduction at $2$ and their N\'eron models over $\Z_2$ are abelian schemes. The polarization $\lambda$ extends to an isomorphism $\cJ_2\to\cJ^\vee_2$, so $P'$ has order $2$ and reduction $0$. By \Cref{lem:mu2}, the schematic closure $H$ of $\{0,P'\}$ in $\cJ^\vee_2$ is isomorphic to $\mu_2$. The isogeny $c$ extends to an isogeny $c_2\colon\cJ^\vee_2\to\cA'_2$ of abelian schemes, whose kernel is finite and flat over $\Z_2$ with generic fibre $\{0,P'\}$. As a finite flat scheme over $\Z_2$ is the schematic closure of its generic fibre, $\ker c_2=H$. The dual abelian scheme of $\cA'_2$ is an abelian scheme with generic fibre $A$, hence equal to $\cA_2$, and the dual isogeny $c_2^\vee$ is the extension $\varphi_2$ of $\varphi$. Its special fibre is the dual of the special fibre of $c_2$, whose kernel is $H_{\F_2}\simeq\mu_{2,\F_2}$. By \cite[Section 15, Theorem 1]{Mumford70}, the kernel of the special fibre of $\varphi_2$ is the Cartier dual of $\mu_{2,\F_2}$, which is the constant group scheme $\torz 2$ and is \'etale. The generic fibre of $\ker\varphi_2$ is also \'etale, so the finite flat group scheme $\ker\varphi_2$ is \'etale over $\Z_2$ \cite[Tag 02GU]{stacks}, and hence the isogeny $\varphi_2$ of abelian schemes is \'etale.

Suppose now that $\ell$ is odd. By the N\'eron mapping property, $\varphi$ and $\psi$ extend to homomorphisms $\varphi_\ell$ and $\psi_\ell$ of N\'eron models with $\psi_\ell\circ\varphi_\ell=[2]$. Since $2$ is invertible in $\Z_\ell$, multiplication by $2$ is \'etale on $\cA_\ell$ \cite[Section 7.3]{BLR}. As $\psi_\ell\circ\varphi_\ell$ is \'etale, $\varphi_\ell$ is unramified \cite[Tag 02GG]{stacks}. On each fibre over $\Z_\ell$, $\varphi_\ell$ is an unramified morphism between smooth varieties of the same dimension, hence flat \cite[Tag 00R4]{stacks}. Since $\cA_\ell$ and $\cJ_\ell$ are flat over $\Z_\ell$, it follows from the fibrewise criterion of flatness \cite[Tag 039B]{stacks} that $\varphi_\ell$ is flat, and hence \'etale.
\end{proof}

\begin{lemma}\label{lem:connected}
Let $X$ be a smooth projective geometrically connected curve over $\Q$, let $x_0\in X(\Q)$, let $J$ be the Jacobian of $X$ and $\iota\colon X\to J$, $x\mapsto[x-x_0]$ the Abel-Jacobi map, and let $\varphi\colon A\to J$ be an isogeny of degree $2$ of abelian varieties over $\Q$. Then
$$W:=X\times_{\iota,J,\varphi}A$$
is a geometrically connected finite \'etale cover of $X$ of degree $2$, and $w:=(x_0,0)\in W(\Q)$.
\end{lemma}

\begin{proof}
As an isogeny in characteristic $0$, $\varphi$ is finite and \'etale of degree $2$, and hence so is its base change $W\to X$. Since $\iota(x_0)=0=\varphi(0)$, we have $w\in W(\Q)$. Suppose that $W$ is not geometrically connected, so that $W_{\C}$ is not connected. Then $W_\C$ is the disjoint union of two copies of $X_\C$, so $W_\C\to X_\C$ has a section. Composing a section with the projection $W\to A$ gives a morphism $g\colon X_\C\to A_\C$ such that $\varphi\circ g=\iota$. Let $g'=g-g(x_0)$. Then $g'(x_0)=0$ and $\varphi\circ g'=\iota-\varphi(g(x_0))=\iota-\iota(x_0)=\iota$. By the universal property of the Jacobian \cite[11.4.1]{BirkenhakeLange}, there is a homomorphism $h\colon J_\C\to A_\C$ such that $g'=h\circ\iota$. Then $(\varphi\circ h)\circ\iota=\iota$, and by the uniqueness part of the same universal property, $\varphi\circ h$ is the identity of $J_\C$. As $\dim A=\dim J$, the homomorphism $h$ is an isogeny, and $1=\deg(\varphi\circ h)=2\deg h$, which is a contradiction.
\end{proof}

Let $N\geq5$ be an integer, let $W$ be a smooth geometrically connected curve over $\Q$ with a finite \'etale morphism $W\to X_\mu(N)$, and let $w\in W(\Q)$ be a point above $\infty$. As $W\to X_\mu(N)$ is \'etale at $w$ and both $w$ and $\infty$ are rational points, it induces an isomorphism of the completed local rings at $\infty$ and at $w$ \cite[Tags 039H and 039M]{stacks}. The completed local ring at $\infty$ is $\Q[[q]]$, so we obtain an embedding
$$\epsilon_w\colon\Q(W)\hookrightarrow\Q((q))$$
extending the $q$-expansion at $\infty$, which we call the \textit{$q$-expansion at $w$}.

\begin{lemma}\label{lem:integral}
Let $N\geq5$ be an integer, let $\iota\colon X_\mu(N)\to J_\mu(N)$ be the Abel-Jacobi map based at $\infty$, and let $\varphi\colon A\to J_\mu(N)$ be an isogeny of degree $2$ over $\Q$ such that for every prime $\ell$ the extension $\varphi_\ell\colon\cA_\ell\to\cJ_\ell$ of $\varphi$ to the N\'eron models over $\Z_\ell$ is \'etale. Let $W=X_\mu(N)\times_{\iota,J_\mu(N),\varphi}A$ and $w=(\infty,0)\in W(\Q)$. If $z\in\Q(W)$ is integral over $\Z[j]$, then $\epsilon_w(z)\in\Z((q))$.
\end{lemma}

\begin{proof}
Fix a prime $\ell$ and let $\cU=\cX_\mu(N)\otimes\Z_\ell$. By \Cref{sec:notation} a), $\cU$ is smooth over $\Z_\ell$ and its generic fibre is an open subscheme of $X_\mu(N)_{\Q_\ell}$ containing $\infty$. By the N\'eron mapping property, the restriction of $\iota$ to $\cU_{\Q_\ell}$ extends to a morphism $\iota_\ell\colon\cU\to\cJ_\ell$. As $\iota(\infty)=0$, the composition of $\iota_\ell$ with the section $\infty\in\cU(\Z_\ell)$ is the zero section. Let
$$\cV=\cU\times_{\iota_\ell,\cJ_\ell,\varphi_\ell}\cA_\ell.$$
Then $\cV\to\cU$ is \'etale, as a base change of $\varphi_\ell$, and $(\infty,0)$ is a section of $\cV$ over $\Z_\ell$ whose generic fibre is $w$. The generic fibre $\cV_{\Q_\ell}=\cU_{\Q_\ell}\times_{J_\mu(N)}A$ is an open subscheme of $W_{\Q_\ell}$, which is irreducible by \Cref{lem:connected}.

Let $u\in\cU$ and $v\in\cV$ be the closed points of the sections $\infty$ and $(\infty,0)$, and let $\OO=\OO_{\cU,u}$ and $R=\OO_{\cV,v}$. The homomorphism $\OO\to R$ is \'etale and both residue fields are $\F_\ell$, so it induces an isomorphism $\widehat\OO\to\widehat R$ of completions \cite[Tags 039H and 039M]{stacks}. By \Cref{sec:notation} b), $\widehat\OO=\Z_\ell[[q]]$, and the section $\infty$ corresponds to the ideal $(q)$. The ring $R$ is a regular local ring, flat over $\Z_\ell$, so it is a domain whose generic point lies in $\cV_{\Q_\ell}$, and its field of fractions is the function field $\Q_\ell(W)$ of $W_{\Q_\ell}$. We obtain field embeddings
$$\Q(W)\subseteq\Q_\ell(W)=\Frac(R)\hookrightarrow\Frac(\widehat R)=\Frac(\Z_\ell[[q]])\subseteq\Q_\ell((q)),$$
and we denote their composition by $\epsilon_\ell$.

We claim that $\epsilon_\ell(f)=\epsilon_w(f)$ for all $f\in\Q(W)$. Let $\mathfrak p\subset R$ be the prime ideal of the section $(\infty,0)$. Then $\mathfrak p\widehat R=q\Z_\ell[[q]]$, so $\epsilon_\ell$ maps the local ring $\OO_{W,w}\subseteq R_{\mathfrak p}$ into the completion $\Q_\ell[[q]]$ of $\Z_\ell[[q]]_{(q)}$, by a local homomorphism. By \Cref{sec:notation} b), the restriction of $\epsilon_\ell$ to $\OO_{X_\mu(N),\infty}$ is the $q$-expansion. The same holds for $\epsilon_w$. Since $\OO_{X_\mu(N),\infty}\to\OO_{W,w}$ induces an isomorphism of completions, there is at most one local homomorphism $\OO_{W,w}\to\Q_\ell[[q]]$ extending the $q$-expansion on $\OO_{X_\mu(N),\infty}$. Hence $\epsilon_\ell$ and $\epsilon_w$ agree on $\OO_{W,w}$, and so on its field of fractions $\Q(W)$, proving the claim.

Now let $z\in\Q(W)$ be integral over $\Z[j]$. By \Cref{sec:notation} b), $\epsilon_\ell(j)\in q^{-1}\Z[[q]]$, so $\epsilon_\ell(z)\in\Frac(\Z_\ell[[q]])$ is integral over $\Z_\ell((q))=\Z_\ell[[q]][q^{-1}]$. The ring $\Z_\ell[[q]]$ is regular, hence normal, and so is its localization $\Z_\ell((q))$, whose field of fractions is $\Frac(\Z_\ell[[q]])$. It follows that $\epsilon_\ell(z)\in\Z_\ell((q))$, and by the claim, the coefficients of $\epsilon_w(z)\in\Q((q))$ lie in $\Z_\ell$. As this holds for every prime $\ell$, we conclude that $\epsilon_w(z)\in\Z((q))$.
\end{proof}

\begin{lemma}\label{lem:wohlfahrt}
Let $N\geq3$ be an odd integer and let $L$ be a subgroup of index $2$ of $\pm\Gamma_1(N)$ containing $-I$ such that every cusp has the same width for $L$ as for $\pm\Gamma_1(N)$. Then $L$ is not a congruence subgroup.
\end{lemma}

\begin{proof}
The group $\Gamma(N)\subseteq\pm\Gamma_1(N)$ is normal in $\SL_2(\Z)$, so $\sigma U^N\sigma^{-1}\in\pm\Gamma_1(N)$ for every $\sigma\in\SL_2(\Z)$, and hence every cusp width of $\pm\Gamma_1(N)$ divides $N$. By assumption the same holds for $L$, so $L(L)$ divides $N$. Suppose that $L$ is a congruence subgroup. By Wohlfahrt's theorem \cite[Theorem 2]{Wohlfahrt64}, in the form given at the end of the proof of \cite[Lemma 4.4.1]{CDT}, every congruence subgroup $\Gamma$ containing $-I$ contains $\pm\Gamma(L(\Gamma))$. Hence $\pm\Gamma(N)\subseteq\pm\Gamma(L(L))\subseteq L$. As $N\geq3$, no element of $-\Gamma(N)$ lies in $\Gamma_1(N)$, so the group $\pm\Gamma_1(N)/\pm\Gamma(N)$ is isomorphic to $\Gamma_1(N)/\Gamma(N)$, which is cyclic of order $N$ (generated by the image of $U$). Hence $2=[\pm\Gamma_1(N):L]$ divides $[\pm\Gamma_1(N):\pm\Gamma(N)]=N$, which is a contradiction, as $N$ is odd.
\end{proof}

\begin{lemma}\label{lem:cdt}
Let $N\geq5$ be an odd integer, let $W\to X_\mu(N)$ be a geometrically connected finite \'etale cover of degree $2$, and let $w\in W(\Q)$ be a point above $\infty$. Then there is no $z\in\Q(W)\setminus\Q(X_\mu(N))$ that is integral over $\Z[j]$ and satisfies $\epsilon_w(z)\in\Z((q))$.
\end{lemma}

\begin{proof}
Suppose the opposite, and let $z$ be such a function. Write $X=X_\mu(N)$ and identify $X(\C)$ with $\Gamma_1(N)\backslash\cH^*$ as in \Cref{sec:notation} c). Since $N\geq5$, the group $\pm\Gamma_1(N)/\{\pm I\}\simeq\Gamma_1(N)$ acts freely on $\cH$. The cover $W(\C)\to X(\C)$ is a connected unramified cover of degree $2$, so its restriction to $\Gamma_1(N)\backslash\cH$ corresponds to a subgroup $L$ of index $2$ of $\pm\Gamma_1(N)$ containing $-I$, and $W(\C)=L\backslash\cH^*$. The two points of $W(\C)$ above $\infty$ are interchanged by the nontrivial automorphism of $W$ over $X$, so we may choose this identification such that $w$ is the cusp $\infty$ of $L\backslash\cH^*$. As $W\to X$ is unramified, the ramification index of $W(\C)\to\SL_2(\Z)\backslash\cH^*$ at every cusp is equal to that of $X(\C)\to\SL_2(\Z)\backslash\cH^*$ at its image. Hence every cusp has the same width for $L$ as for $\pm\Gamma_1(N)$. In particular, the cusp $\infty$ has width $1$ for $L$, so $q=e^{2\pi i\tau}$ is a local parameter at $\infty$ on $L\backslash\cH^*$, and it is the pullback of the parameter $q$ at $\infty\in X(\C)$. It follows that the Fourier expansion at $\infty$ of $z$, viewed as an $L$-invariant meromorphic function on $\cH$, is $\epsilon_w(z)\in\Z((q))$.

Since $z$ satisfies a monic equation whose coefficients are polynomials in $j$, and $j$ is holomorphic on $\cH$, the function $z$ is holomorphic on $\cH$. Choose $m\geq0$ such that $q^m\epsilon_w(z)\in\Z[[q]]$, and let $F=z\Delta^m$. Then $F$ is holomorphic on $\cH$, satisfies $F(\gamma\tau)=(c\tau+d)^{12m}F(\tau)$ for all $\gamma=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in L$, is meromorphic at the cusps, and its Fourier expansion at $\infty$ lies in $\Z[[q]]$, as $\Delta\in q\Z[[q]]$. Note that $\Z[[q]]\subseteq\Z[[e^{\pi i\tau}]]$, which is the normalization used in \cite{CDT}. By \cite[Theorem 1.0.1]{CDT}, $F$ is a modular form for some congruence subgroup $\Gamma'$. As $\Delta^m$ is a modular form of weight $12m$ for $\SL_2(\Z)$ without zeros on $\cH$, the function $z=F/\Delta^m$ is invariant under $\Gamma'$.

On the other hand, let $\sigma$ be the nontrivial automorphism of $W$ over $X$, which is defined over $\Q$ as $W\to X$ is finite \'etale of degree $2$. As $z\notin\Q(X)=\Q(W)^\sigma$, we have $\sigma(z)\neq z$ in $\Q(W)\subseteq\C(W)$. As $W$ is geometrically connected, $W_\C\to X_\C$ is a Galois cover whose Galois group is generated by $\sigma$, so $\C(X)=\C(W)^\sigma$, and hence $z\notin\C(X)$. Thus $z$ is not invariant under $\pm\Gamma_1(N)$, and its stabilizer in $\pm\Gamma_1(N)$ is $L$. It follows that $\Gamma'\cap\pm\Gamma_1(N)\subseteq L$, so $L$ is a congruence subgroup, which contradicts \Cref{lem:wohlfahrt}.
\end{proof}

\begin{proof}[Proof of \Cref{thm:inj}]
Suppose the opposite. The isomorphism $J_1(N)\simeq J_\mu(N)$ over $\Q$ extends to an isomorphism of N\'eron models over $\Z_2$, so the kernel of the reduction map $J_\mu(N)(\Q)_\tor\to J_\mu(N)(\F_2)$ is nontrivial. By \Cref{lem:kernel_order2}, it contains a point $P$ of order $2$. The Jacobian $J_\mu(N)$ is principally polarized and has good reduction at $2$, as $N$ is odd, so by \Cref{lem:isogeny} there is an isogeny $\varphi\colon A\to J_\mu(N)$ of degree $2$ over $\Q$ such that $\varphi_\ell$ is \'etale for every prime $\ell$. Let $\iota\colon X_\mu(N)\to J_\mu(N)$ be the Abel-Jacobi map based at $\infty$. By \Cref{lem:connected}, $W=X_\mu(N)\times_{\iota,J_\mu(N),\varphi}A$ is a geometrically connected finite \'etale cover of $X_\mu(N)$ of degree $2$, and $w=(\infty,0)\in W(\Q)$.

Let $y\in\Q(W)\setminus\Q(X_\mu(N))$. As $\Q(X_\mu(N))$ is a finite extension of $\Q(j)$, the function $y$ is algebraic over $\Q(j)$. Let $y^n+a_1y^{n-1}+\dots+a_n=0$ with $a_i\in\Q(j)$, and let $d\in\Z[j]$ be nonzero with $da_i\in\Z[j]$ for all $i$. Then $z=dy$ satisfies $z^n+da_1z^{n-1}+\dots+d^na_n=0$, so it is integral over $\Z[j]$, and $z\notin\Q(X_\mu(N))$. By \Cref{lem:integral}, $\epsilon_w(z)\in\Z((q))$, which contradicts \Cref{lem:cdt}.
\end{proof}

\begin{remark}\label{rem:J0}
The analogue of \Cref{thm:inj} for $J_0(N)$ is false. For example, $J_0(17)(\Q)\simeq\torz4$ and the reduction modulo $2$ of a generator has order $2$ \cite[Remark after Proposition 3.4]{DKSS}, and $J_0(15)(\Q)\simeq\torz2\times\torz4$ has order $8$, while $\#J_0(15)(\F_2)=4$ (see \Cref{sec:numerics}). The step of the proof above that has no analogue for $X_0(N)$ is \Cref{lem:wohlfahrt}, where we use that $[\pm\Gamma_1(N):\pm\Gamma(N)]=N$ is odd. The index $[\pm\Gamma_0(15):\pm\Gamma(15)]=60$ is even, and so is $[\pm\Gamma_0(p):\pm\Gamma(p)]=p(p-1)/2$ for a prime $p\equiv1\pmod4$, and $\pm\Gamma_0(17)$ does have a congruence subgroup of index $2$ with the same cusp widths, namely the group of matrices in $\pm\Gamma_0(17)$ whose lower right entry is a square modulo $17$.
\end{remark}

\begin{remark}
One could also try to conclude the proof of \Cref{thm:inj} using \cite[Theorem 7.4.10]{CDT}, which says that the connected component containing the cusp $\infty$ of the smooth locus of the minimal regular model of the modular curve $X(N)$ over the ring of integers $\OO_K$ of a finite extension $K$ of $\Q(\zeta_N)$ has the same algebraic fundamental group as $\Spec\OO_K$. The pullback of $W$ to $X(N)$ is geometrically connected, as $[\pm\Gamma_1(N):\pm\Gamma(N)]=N$ is odd, and one would show, using the N\'eron mapping property and purity of the branch locus, that it extends to a finite \'etale cover of this model, which is impossible. The proof of \cite[Theorem 7.4.10]{CDT} is only sketched in \cite{CDT}, so we have used \cite[Theorem 1.0.1]{CDT} instead.
\end{remark}

\section{The index of the Eisenstein ideal at \texorpdfstring{$2$}{2}}\label{sec:index}

In this section we extend Ohta's computation of the index of the Eisenstein ideal \cite[Theorem 2.4.2]{Ohta13} to the prime $2$. We use the notation of \cite[Sections 1 and 2]{Ohta13}, with $N=p$. The proof of \cite[Theorem 2.4.2]{Ohta13} uses that the residue characteristic is odd only to show that the constant terms $-B_{2,\chi}/4$ of the Eisenstein series $E_{2,\chi}$ of \cite[(2.1.3)]{Ohta13} are integral, at the beginning of the proof and at the end of the proof of \cite[Lemma 2.4.6]{Ohta13}. The following lemma takes care of both places.

\begin{lemma}\label{lem:bernoulli}
Let $p\geq5$ be a prime and let $\chi$ be a nontrivial even Dirichlet character modulo $p$. Then
$$\frac{B_{2,\chi}}{4}=\sum_{a=1}^{(p-1)/2}\beta(a)\chi(a),\qquad\text{where}\qquad\beta(a)=\frac{a(a-p)}{2p}\in\frac1p\Z.$$
\end{lemma}

\begin{proof}
By \cite[(2.1.5)]{Ohta13} (see also \cite[Exercise 4.2]{Washington}), $B_{2,\chi}=\frac1p\sum_{a=1}^{p}\chi(a)a^2$. As $\chi(p)=0$ and $\chi(p-a)=\chi(a)$, grouping the terms for $a$ and $p-a$ gives
$$B_{2,\chi}=\frac1p\sum_{a=1}^{(p-1)/2}\chi(a)\left(a^2+(p-a)^2\right)=\frac1p\sum_{a=1}^{(p-1)/2}\chi(a)\left(2a(a-p)+p^2\right).$$
Since $\chi$ is even and nontrivial, $\sum_{a=1}^{(p-1)/2}\chi(a)=\frac12\sum_{a=1}^{p-1}\chi(a)=0$, so
$$B_{2,\chi}=\frac2p\sum_{a=1}^{(p-1)/2}\chi(a)a(a-p),$$
which is the claimed formula. Since $p$ is odd, exactly one of $a$ and $a-p$ is even, so $\beta(a)\in\frac1p\Z$.
\end{proof}

\begin{proposition}\label{prop:index}
Let $p\geq5$ be a prime and let $\OO$ be the ring of integers of a finite extension of $\Q_2$. Then
$$|h_2(\Gamma_1(p);\OO):I_{\infty,\OO}|=|\OO:c(p)\OO|.$$
In particular, $|\T/I|=2^{v_2(c(p))}=|C_1(p)[2^\infty]|$.
\end{proposition}

\begin{proof}
Ohta proves the first statement for the ring of integers $\OO$ of a finite extension of $\Q_\ell$, where $\ell\neq2,p$ \cite[Theorem 2.4.2]{Ohta13}. We go through his proof for $\ell=2$. Note that $c(p)\neq0$ by \eqref{eq:cp}. The results of \cite[Sections 1 and 2.1--2.3]{Ohta13} that the proof uses, namely \cite[Corollary 1.3.6, Remark 1.3.8, Proposition 2.1.13, Corollary 2.1.14, Corollary 2.2.7, Proposition 2.2.8, Proposition 2.3.4 and Proposition 2.3.6]{Ohta13}, are stated and proved for all $\Z[1/p]$-algebras, all integral domains of characteristic $0$, all principal ideal domains, or all rings of integers of finite extensions of $\Q_\ell$ with $\ell\neq p$, so they hold for $\ell=2$. In particular, by \cite[Proposition 2.3.6]{Ohta13}, the group $h_2(\Gamma_1(p);\OO)/I_{\infty,\OO}$ is isomorphic to the congruence module attached to the exact sequence
$$0\to S_2(\Gamma_1(p);\OO)\to M_2^\infty(\Gamma_1(p);\OO)\xrightarrow{\ \Res\ }\OO[C_\infty]^0\to0$$
of \cite[(2.3.5)]{Ohta13} and its splitting over the field of fractions of $\OO$. As in \cite[Section 2.4]{Ohta13}, since the formation of congruence modules commutes with flat extensions, we may assume that $\OO$ contains the values of all characters of $G$.

As explained above, Ohta's computation of the order of this congruence module in \cite[Section 2.4]{Ohta13} uses that $\ell$ is odd at two places, and we now show that both remain valid for $\ell=2$. First, \cite[Lemma 2.4.6]{Ohta13} and the definition of the lattice $L_2$ before it require that the Eisenstein series $E_{2,\chi}$ lie in $M_2^\infty(\Gamma_1(p);\OO)$. By \cite[(2.1.3)]{Ohta13} the $q$-expansion of $E_{2,\chi}$ is
$$-\frac{B_{2,\chi}}{4}+\sum_{n\geq1}\Big(\sum_{0<t\mid n}\chi(t)t\Big)q^n,$$
which lies in $\OO[[q]]$ by \Cref{lem:bernoulli}, as $\beta(a)\in\frac1p\Z\subseteq\OO$. Hence $E_{2,\chi}\in M_2^\infty(\Gamma_1(p);\OO)$ by the $q$-expansion principle \cite[Proposition 1.1.10]{Ohta13}. Second, at the end of the proof of \cite[Lemma 2.4.6]{Ohta13} it is shown that condition (iii) there implies condition (i). Let $\chi_0$ be a generator of the character group of $G$, let $r=(p-3)/2$, and suppose that $x_1,\dots,x_r$ satisfy condition (iii), i.e. that
$$v(a):=\sum_{i=1}^rx_i\chi_0^i(a)\in\OO\qquad\text{for all }a\in G.$$
Then by \Cref{lem:bernoulli},
$$\sum_{i=1}^rx_i\frac{B_{2,\chi_0^i}}{4}=\sum_{i=1}^rx_i\sum_{a=1}^{(p-1)/2}\beta(a)\chi_0^i(a)=\sum_{a=1}^{(p-1)/2}\beta(a)v(a)\in\OO,$$
which is condition (i). The other parts of the proof of \cite[Lemma 2.4.6]{Ohta13} use an auxiliary prime different from $p$ and from the residue characteristic, which exists for $\ell=2$ as well, and \cite[Lemmas 2.4.8 and 2.4.9]{Ohta13} only use that $p$ is invertible in $\OO$. The conclusion $|h_2(\Gamma_1(p);\OO):I_{\infty,\OO}|=|\OO:c(p)\OO|$ now follows as in \cite[proof of Theorem 2.4.2]{Ohta13}.

For the last statement, take $\OO=\Z_2$. Then $h_2(\Gamma_1(p);\Z_2)=\T$ and $I_{\infty,\Z_2}=I$, so $|\T/I|=|\Z_2:c(p)\Z_2|=2^{v_2(c(p))}$, which is equal to $|C_1(p)[2^\infty]|$ by \eqref{eq:cp}.
\end{proof}

\section{Proof of \texorpdfstring{Theorem~\ref{main_theorem}}{Theorem 1.2}}\label{sec:proof}

\begin{lemma}\label{lem:annihilation}
Let $p\geq5$ be a prime. Then the Eisenstein ideal $I$ annihilates $J_1(p)(\Q)[2^\infty]$.
\end{lemma}

\begin{proof}
By \cite[Corollary 2.1.14]{Ohta13}, $I$ is generated by $\tau$ and the elements $\eta_\ell$, for primes $\ell\neq p$. The element $\tau$ annihilates $J_1(p)(\Q)_\tor$ by \cite[Lemmas 3.1.5 and 3.1.6]{Ohta13}, and for every odd prime $\ell\neq p$, the element $\eta_\ell$ annihilates $J_1(p)(\Q)[2^\infty]$ by \cite[Remark 3.1.4]{Ohta13}. It remains to show that $\eta_2$ annihilates $J_1(p)(\Q)[2^\infty]$.

By \eqref{eq:ES}, $T_2=\Frob_2+\diamondop2\Ver_2$ on the special fibre of the N\'eron model of $J_1(p)$ over $\Z_2$. The Frobenius $\Frob_2$ acts trivially on $J_1(p)(\F_2)$, and since $\Ver_2\circ\Frob_2=[2]$, the Verschiebung $\Ver_2$ acts on $J_1(p)(\F_2)$ as multiplication by $2$. Hence $\eta_2=T_2-1-2\diamondop2$ annihilates $J_1(p)(\F_2)$. Let $P\in J_1(p)(\Q)[2^\infty]$. As $\eta_2$ commutes with the reduction map, $\eta_2(P)\in J_1(p)(\Q)_\tor$ reduces to $0$ in $J_1(p)(\F_2)$, and so $\eta_2(P)=0$ by \Cref{thm:inj}.
\end{proof}

The following lemma is the analogue at $2$ of \cite[Lemma 3.2.6]{Ohta13}, and its proof follows Ohta's. Instead of the isomorphism of Cartier and Serre we use Cartier duality, which makes the compatibility with all the Hecke operators, including $T_2$, transparent.

\begin{lemma}\label{lem:mult_one}
Let $p\geq5$ be a prime, let $\mathfrak m$ be a maximal ideal of $\T$ and $\kappa=\T/\mathfrak m$, and let $B$ be the special fibre of the N\'eron model of $J_1(p)$ over $\Z_2$. Then $\dim_\kappa B(\overline\F_2)[\mathfrak m]\leq1$.
\end{lemma}

\begin{proof}
Let $k=\overline\F_2$, and denote the base change of $B$ to $k$ also by $B$. As $\T$ is finite over $\Z_2$, we have $2\in\mathfrak m$, so $B(k)[\mathfrak m]\subseteq B(k)[2]$. For a commutative group scheme $D$ over $k$ we denote by $\omega_D$ its cotangent space at the origin.

Let $B^\vee$ be the dual abelian variety of $B$. Applying \cite[Section 15, Theorem 1]{Mumford70} to multiplication by $2$, whose dual is multiplication by $2$ on $B^\vee$, we see that $B^\vee[2]$ is canonically the Cartier dual of $B[2]$. Let $e_2\colon B[2]\times B^\vee[2]\to\mu_2$ be the corresponding pairing. It follows from the construction of this duality that $e_2(uP,Q)=e_2(P,u^\vee Q)$ for every endomorphism $u$ of $B$. For $P\in B[2](k)$ let $\chi_P=e_2(P,\cdot)\colon B^\vee[2]\to\mu_2$. Let $s$ be the coordinate on $\mu_2=\Spec k[s]/(s^2-1)$, and define
$$\iota\colon B[2](k)\otimes_{\F_2}k\to\omega_{B^\vee[2]},\qquad P\otimes c\mapsto c\,\chi_P^*(ds/s).$$
This is well defined, as $\chi_{P+Q}=\chi_P\chi_Q$ and the pullback of the invariant differential $ds/s$ by a product of two homomorphisms to $\mu_2$ is the sum of the two pullbacks. We claim that $\iota$ is injective. As $k$ is perfect, the reduced subgroup scheme of $B[2]$ is a direct factor of $B[2]$, and it is the constant group scheme $(\torz2)^r$, where $r=\dim_{\F_2}B[2](k)$. Dually, $\mu_2^r$ is a direct factor of $B^\vee[2]$, and if $P_1,\dots,P_r$ is a basis of $B[2](k)$, then $\chi_{P_1},\dots,\chi_{P_r}$ are the compositions of the projection $B^\vee[2]\to\mu_2^r$ with the $r$ coordinate projections. The differentials $ds_i/s_i$ form a basis of $\omega_{\mu_2^r}$, and pullback by a projection onto a direct factor is injective on cotangent spaces, so $\iota$ is injective. Note also that the tangent space of $B^\vee[2]$ is the kernel of the differential of $[2]$ on the tangent space of $B^\vee$, and this differential is $0$, so restriction gives an isomorphism $\omega_{B^\vee}\simeq\omega_{B^\vee[2]}$.

Let $\lambda\colon B\to B^\vee$ be the principal polarization, i.e. the reduction of the canonical polarization of $J_1(p)$, and for an endomorphism $u$ of $B$ let $u^\dagger=\lambda^{-1}u^\vee\lambda$ be its Rosati transpose. Composing $\iota$ with the isomorphism $\omega_{B^\vee[2]}\simeq\omega_{B^\vee}$ and with $\lambda^*\colon\omega_{B^\vee}\to\omega_B$, we obtain an injection $\iota_B\colon B[2](k)\otimes_{\F_2}k\hookrightarrow\omega_B$. Since $\chi_{uP}=\chi_P\circ u^\vee$ and $u^\vee\lambda=\lambda u^\dagger$, it satisfies
\begin{equation}\label{eq:rosati}
\iota_B(uP)=(u^\dagger)^*\iota_B(P)\qquad\text{for every endomorphism $u$ of $B$}.
\end{equation}

We now identify $\omega_B$ with a space of cusp forms. Fix a primitive $p$-th root of unity $\zeta$ in $k$, and the corresponding isomorphism $\torz p\simeq\mu_p$ over $k$. It identifies $X_1(p)_k$ with $X_\mu(p)_k$, compatibly with the diamond and Hecke operators \cite[Section 3.1]{Ohta13}. Hence $\omega_B=H^0(X_\mu(p)_k,\Omega^1)=S_2(\Gamma_1(p);k)$ \cite[Definition 1.1.7 and Proposition 1.1.8]{Ohta13}, and $t\in\T$ acts on $S_2(\Gamma_1(p);k)$ as the pullback $t^*$ by the corresponding endomorphism of $B$. This holds over $\Q$ by \cite[Section 1.2]{Ohta13}, the space $S_2(\Gamma_1(p);\Z_2)=H^0(X_\mu(p)_{\Z_2},\Omega^1)$ is the cotangent space at the origin of the N\'eron model of $J_\mu(p)$ over $\Z_2$, to which these endomorphisms extend, and the statement over $k$ follows by base change. Note that this description of the action of $T_2$ on $S_2(\Gamma_1(p);k)$ does not use the Hecke correspondence in characteristic $2$.

Finally, we compare $t^\dagger$ with $t$. Let $w=w_\zeta$ be the involution of \cite[(1.2.6)]{Ohta13}, which is defined over $\Q(\zeta_p)^+$, and denote by the same symbol the automorphisms it induces on $J_\mu(p)$ and on $B$. The Rosati involution of the canonical polarization of a Jacobian maps the endomorphism induced by a correspondence to the endomorphism induced by the transposed correspondence \cite[Proposition 11.5.3]{BirkenhakeLange}. The transpose of $\diamondop a$ is $\diamondop a^{-1}$. For a prime $\ell\neq p$, the transpose of $T_\ell$ is $\diamondop\ell^{-1}T_\ell$, since for an isogeny $\phi\colon E\to E/C$ of degree $\ell$ and $\alpha\colon\mu_p\hookrightarrow E$ we have $\widehat\phi\circ\phi\circ\alpha=\ell\alpha$. Comparing with \cite[(1.2.7)]{Ohta13}, we get $t^\dagger=w^{-1}tw$ for $t=\diamondop a$ and for $t=T_\ell$ with $\ell\neq p$, as endomorphisms of $J_\mu(p)$ over $\Q(\zeta_p)$. As $h_2(\Gamma_1(p);\Z)$ is commutative, both $t\mapsto t^\dagger$ and $t\mapsto w^{-1}tw$ are ring homomorphisms from $h_2(\Gamma_1(p);\Z[1/p])$ to $\End(J_\mu(p)_{\Q(\zeta_p)})\otimes\Z[1/p]$, and $h_2(\Gamma_1(p);\Z[1/p])$ is generated over $\Z[1/p]$ by the $\diamondop a$ and the $T_\ell$ with $\ell\neq p$ \cite[Remark 1.3.8(3)]{Ohta13}. Hence $t^\dagger=w^{-1}tw$ for all $t\in h_2(\Gamma_1(p);\Z)$, in particular for $T_2$ and $T_p$, and these identities between endomorphisms of $J_\mu(p)$ also hold for their reductions on $B$. By \eqref{eq:rosati}, $\iota_B(tP)=(w^{-1}tw)^*\iota_B(P)=w^*t^*(w^{-1})^*\iota_B(P)$, so $\iota':=(w^{-1})^*\circ\iota_B$ satisfies $\iota'(tP)=t^*\iota'(P)$ for all $t\in\T$. Restricting $\iota'$ to the $\mathfrak m$-torsion, we obtain an injective homomorphism of $\T$-modules
$$B(k)[\mathfrak m]\otimes_{\F_2}k\hookrightarrow S_2(\Gamma_1(p);k)[\mathfrak m]=S_2(\Gamma_1(p);\F_2)[\mathfrak m]\otimes_{\F_2}k.$$
Here $\T$ acts on $S_2(\Gamma_1(p);\F_2)$ through $\T/2\T=h_2(\Gamma_1(p);\F_2)$ \cite[Remark 1.3.8(1)]{Ohta13}. By the perfect pairing
$$S_2(\Gamma_1(p);\F_2)\times h_2(\Gamma_1(p);\F_2)\to\F_2,\qquad(f,t)\mapsto a(1;f|t)$$
of \cite[Remark 1.3.8(2)]{Ohta13}, the space $S_2(\Gamma_1(p);\F_2)[\mathfrak m]$ is isomorphic to $\Hom_{\F_2}(\kappa,\F_2)$, which has dimension $[\kappa:\F_2]$ over $\F_2$. It follows that $\dim_{\F_2}B(k)[\mathfrak m]\leq[\kappa:\F_2]$, i.e. $\dim_\kappa B(k)[\mathfrak m]\leq1$.
\end{proof}

\begin{proof}[Proof of \Cref{main_theorem}]
By \cite[Theorem I]{Ohta13}, $J_1(p)(\Q)[\ell^\infty]=C_1(p)[\ell^\infty]$ for every odd prime $\ell$, so it suffices to show that $M:=J_1(p)(\Q)[2^\infty]$ is equal to $C_1(p)[2^\infty]$. As $C_1(p)[2^\infty]\subseteq M$, it suffices to show that $|M|\leq|C_1(p)[2^\infty]|$.

The group $M$ is a finite $\T$-module, and it is annihilated by $I$ by \Cref{lem:annihilation}. As $\T$ is finite over $\Z_2$, we have $\T=\prod_{\mathfrak m}\T_{\mathfrak m}$ and $M=\bigoplus_{\mathfrak m}M_{\mathfrak m}$, where $\mathfrak m$ runs through the maximal ideals of $\T$. Fix $\mathfrak m$, let $\kappa=\T/\mathfrak m$, and let $D=\Hom(M_{\mathfrak m},\Q_2/\Z_2)$ be the Pontryagin dual of $M_{\mathfrak m}$, which is a $\T_{\mathfrak m}$-module annihilated by $I\T_{\mathfrak m}$, with $|D|=|M_{\mathfrak m}|$. The reduction map is injective by \Cref{thm:inj} and commutes with the action of $\T$, so it embeds $M_{\mathfrak m}[\mathfrak m]$ into $B(\overline\F_2)[\mathfrak m]$, where $B$ is as in \Cref{lem:mult_one}. By \Cref{lem:mult_one}, $\dim_\kappa M_{\mathfrak m}[\mathfrak m]\leq1$. The $\kappa$-vector space $D/\mathfrak mD$ is dual to $M_{\mathfrak m}[\mathfrak m]$, so it has dimension at most $1$, and by Nakayama's lemma $D$ is a cyclic $\T_{\mathfrak m}$-module. As $D$ is annihilated by $I\T_{\mathfrak m}$, it is a quotient of $\T_{\mathfrak m}/I\T_{\mathfrak m}$, so $|M_{\mathfrak m}|=|D|\leq|\T_{\mathfrak m}/I\T_{\mathfrak m}|$. Taking the product over all $\mathfrak m$ and using \Cref{prop:index}, we obtain
$$|M|\leq|\T/I|=|C_1(p)[2^\infty]|,$$
completing the proof.
\end{proof}

\begin{corollary}\label{cor:hecke_module}
Let $p\geq5$ be a prime. Then $J_1(p)(\Q)[2^\infty]\simeq\T/I$ as $\T$-modules. In particular, $I$ is the annihilator of $J_1(p)(\Q)[2^\infty]$ in $\T$.
\end{corollary}

\begin{proof}
The group $G$ acts simply transitively on the rational cusps of $X_1(p)$ through the diamond operators (see \cite[(1.2.9)]{Ohta13}). Let $c$ be a rational cusp and $g$ a generator of $G$. Then the group of divisors of degree $0$ supported on the rational cusps is isomorphic, as a $\Z[G]$-module, to the augmentation ideal of $\Z[G]$, so it is generated as a $\Z[G]$-module by $\diamondop gc-c$, as $G$ is cyclic (see also \cite[proof of Proposition 3.2.7]{Ohta13}). The map from divisors to $J_1(p)$ commutes with the diamond operators, so $C_1(p)$ is generated as a $\Z[G]$-module by the class of $\diamondop gc-c$, where $G$ acts on $J_1(p)$ through the diamond operators. As the diamond operators lie in $h_2(\Gamma_1(p);\Z)$, it follows that $C_1(p)[2^\infty]$ is a cyclic $\T$-module, and as it is annihilated by $I$ (\Cref{lem:annihilation}), it is a quotient of $\T/I$. These two groups have the same order by \Cref{prop:index}, so $C_1(p)[2^\infty]\simeq\T/I$, and $C_1(p)[2^\infty]=J_1(p)(\Q)[2^\infty]$ by \Cref{main_theorem}.
\end{proof}

\section{Numerical checks}\label{sec:numerics}

The proofs above do not use computer calculations. In this section we describe the computations we did to test \Cref{thm:inj}, \Cref{prop:index} and our conventions in small cases. As \Cref{conj:CES} was already known for $p\leq157$, these computations do not prove anything new. We used Magma \cite{magma}. For integers $a_1,\dots,a_k$ we write $(a_1,\dots,a_k)$ for the group $\torz{a_1}\times\dots\times\torz{a_k}$, and an exponent denotes repetition, so that $(2^3)=(2,2,2)$.

By \Cref{thm:inj} and \Cref{main_theorem}, the reduction map embeds $C_1(p)$ into $J_1(p)(\F_2)$, so $c(p)$ divides $\#J_1(p)(\F_2)$ and
$$\dim_{\F_2}C_1(p)[2]\leq\dim_{\F_2}J_1(p)(\F_2)[2].$$
To compute $c(p)$ we use \Cref{lem:bernoulli}. Let $n=(p-1)/2$, let $g$ be a generator of $(\torz p)^\times$, and extend $\beta$ to $G$ by $\beta(\pm a)=\beta(a)$ for $1\leq a\leq n$. Then $|c(p)|=p\,|\Res(\Phi,F)|$, where $\Phi=(x^n-1)/(x-1)$ and $F=\sum_{i=0}^{n-1}\beta(g^i)x^i$. We compute $\#J_1(p)(\F_2)$ using the Eichler-Shimura relation, as the product, over the Galois orbits of even Dirichlet characters $\varepsilon$ modulo $p$, of the norms of $\det(1+2\varepsilon(2)-T_2)$ on $S_2(\Gamma_0(p),\varepsilon)$. We compute $T_2$ on the cuspidal subspace of the sign $+1$ quotient of the space of modular symbols of weight $2$ and character $\varepsilon$, which is isomorphic to $S_2(\Gamma_0(p),\varepsilon)$ as a Hecke module (the full space of cuspidal modular symbols has twice the dimension, and would give the square of $\#J_1(p)(\F_2)$). For all primes $11\leq p\leq139$ we \gitlink{orders.m}{compute} that $c(p)$ divides $\#J_1(p)(\F_2)$ \github{orders.m}{Claim 1}. The primes $p$ in this range for which $c(p)$ is even are listed in \Cref{table:checks}, where $N_2:=\#J_1(p)(\F_2)$ and $d_2:=\dim_{\F_2}J_1(p)(\F_2)[2]$ \github{orders.m}{Claim 2}.

We also \gitlink{two_rank.m}{compute} $d_2$ for the primes in \Cref{table:checks} \github{two_rank.m}{Claim 3}. The isomorphism of Cartier and Serre \cite[Proposition 10]{Serre58}, which sends the class of a divisor $D$ with $2D=\divisor(f)$ to $df/f$, identifies $J_1(p)(\F_2)[2]$ with the space of regular differentials on $X_\mu(p)_{\F_2}$ that are defined over $\F_2$ and fixed by the Cartier operator. On $q$-expansions at $\infty$, the Cartier operator on $S_2(\Gamma_1(p);\F_2)$ is $U_2\colon\sum a_kq^k\mapsto\sum a_{2k}q^k$, so $J_1(p)(\F_2)[2]$ is isomorphic to the kernel of $U_2-1$ on $S_2(\Gamma_1(p);\F_2)$. We compute $S_2(\Gamma_1(p);\Z)$ as the lattice of cusp forms with integral $q$-expansions, reduce it modulo $2$, and compute the matrix of $U_2$ from the $q$-expansions up to twice the Sturm bound.

Finally, we compute the congruence module of \Cref{prop:index} directly. For $f=\sum_\chi x_\chi E_{2,\chi}$, where $\chi$ runs through the nontrivial characters of $G$, put $v(d)=\sum_\chi x_\chi\chi(d)$ for $d\in G$, so that $\sum_{d\in G}v(d)=0$. By \cite[Proposition 2.2.8]{Ohta13} and \Cref{lem:bernoulli}, the residue of $f$ is
\begin{align*}
\Res(f)&=-\sum_{a\in G}\Big(\sum_{c\in G}\beta(c)v(ac)\Big)[a^{-1}]_\infty\\
&=\sum_{i=1}^{n-1}\Big(\sum_{j=1}^{n-1}H_{ij}v(g^j)\Big)\big([g^{-i}]_\infty-[1]_\infty\big),
\end{align*}
where $H_{ij}=\beta(g^{-i})-\beta(g^{j-i})$, and by \cite[Lemma 2.4.6]{Ohta13} (see the proof of \Cref{prop:index}) $f$ lies in the lattice $L_1$ of \cite[(2.4.3)]{Ohta13} if and only if all $v(d)$ are integral. It follows that the congruence module of \Cref{prop:index} is isomorphic to the cokernel of $H$ over $\OO$ (first for $\OO$ containing the values of the characters of $G$, and then, by flat base change, for $\OO=\Z_2$). For $\OO=\Z_2$ this cokernel is isomorphic to $\T/I$ by \cite[Proposition 2.3.6]{Ohta13}, and hence to $J_1(p)(\Q)[2^\infty]$ by \Cref{cor:hecke_module}. We \gitlink{congruence_module.m}{compute} the $2$-primary part of the cokernel of $pH$ for the primes in \Cref{table:checks} \github{congruence_module.m}{Claim 4}. For $p\leq113$ it agrees with the group $J_1(p)(\Q)[2^\infty]$ determined by De Leo and Stoll \cite[Table 4.5]{DeLeoStoll} \github{congruence_module.m}{Claim 5}.

\begin{table}[ht]
\centering
\caption{The primes $11\leq p\leq139$ for which $c(p)$ is even.}
\label{table:checks}
\begin{tabular}{rrrrll}
\toprule
$p$ & $v_2(c(p))$ & $v_2(N_2)$ & $d_2$ & $\operatorname{coker}(H)\otimes\Z_2$ & $J_1(p)(\Q)[2^\infty]$ \cite{DeLeoStoll}\\
\midrule
$17$ & $3$ & $3$ & $1$ & $(8)$ & $(8)$\\
$29$ & $6$ & $8$ & $5$ & $(4^3)$ & $(4^3)$\\
$31$ & $2$ & $2$ & $2$ & $(2^2)$ & $(2^2)$\\
$41$ & $4$ & $8$ & $2$ & $(16)$ & $(16)$\\
$43$ & $2$ & $2$ & $2$ & $(2^2)$ & $(2^2)$\\
$73$ & $3$ & $3$ & $3$ & $(2^3)$ & $(2^3)$\\
$89$ & $3$ & $11$ & $5$ & $(2^3)$ & $(2^3)$\\
$97$ & $4$ & $4$ & $1$ & $(16)$ & $(16)$\\
$109$ & $4$ & $10$ & $6$ & $(4^2)$ & $(4^2)$\\
$113$ & $20$ & $32$ & $9$ & $(4^2,16^4)$ & $(4^2,16^4)$\\
$127$ & $8$ & $8$ & $8$ & $(2^8)$ & \\
$137$ & $5$ & $10$ & $2$ & $(32)$ & \\
\bottomrule
\end{tabular}
\end{table}

In all cases in \Cref{table:checks}, the $2$-rank of $\operatorname{coker}(H)\otimes\Z_2$ is at most $\dim_{\F_2}J_1(p)(\F_2)[2]$, as it must be by \Cref{thm:inj} and \Cref{cor:hecke_module}. For $p\in\{17,31,43,73,97,127\}$ we have $v_2(c(p))=v_2(\#J_1(p)(\F_2))$, so \Cref{thm:inj} and \Cref{main_theorem} imply that the reduction map induces an isomorphism $C_1(p)[2^\infty]\simeq J_1(p)(\F_2)[2^\infty]$. In these cases the $2$-rank of $J_1(p)(\F_2)$ is equal to the $2$-rank of $\operatorname{coker}(H)\otimes\Z_2$. For example, for $p=73$ the group $J_1(73)(\F_2)[2^\infty]$ has order $8$ and $2$-rank $3$, which is the smallest $2$-rank allowed by \Cref{thm:inj}, as $J_1(73)(\Q)[2^\infty]\simeq(2^3)$. For $p=127$, which is outside the range of \cite[Table 4.5]{DeLeoStoll}, the group $J_1(127)(\F_2)[2^\infty]$ has order $2^8$ and $2$-rank $8$, so it is isomorphic to $(2^8)$, in agreement with $\operatorname{coker}(H)\otimes\Z_2$.

We also test \Cref{thm:inj} at the composite level $N=15$. The curve $X_1(15)$ has genus $1$ and rational points (its rational cusps), so $J_1(15)$ is isomorphic to $X_1(15)$. Using the Tate normal form $y^2+(1-c)xy-by=x^3-bx^2$ of an elliptic curve with the point $(0,0)$ of order $15$, we \gitlink{level15.m}{compute} that $X_1(15)$ is isomorphic to the elliptic curve with Cremona label 15a8 \cite{Cremona97}, that $J_1(15)(\Q)\simeq\torz4$ and $J_1(15)(\F_2)\simeq\torz4$, and that the reduction map $J_1(15)(\Q)\to J_1(15)(\F_2)$ is injective, and hence an isomorphism \github{level15.m}{Claim 6}. For each of the other seven elliptic curves $E$ in the isogeny class of 15a8, the reduction map $E(\Q)_\tor\to E(\F_2)$ is not injective. One of them is $J_0(15)$, which is 15a1, and $J_0(15)(\Q)\simeq\torz2\times\torz4$ has order $8$, while $\#J_0(15)(\F_2)=4$ \github{level15.m}{Claim 7}. Thus $J_1(15)$ is the only elliptic curve in its isogeny class whose rational torsion injects into its group of $\F_2$-points.

All computations were done with Magma V2.30-1 on the \textit{Mordell} server at the Department of Mathematics, University of Zagreb (AMD EPYC 9175F, 384 GB of RAM). The computations of $d_2$ for the primes in \Cref{table:checks} took about $13$ minutes of CPU time, about $6$ minutes of which for $p=137$, and the other computations a few seconds.

\bibliographystyle{siam}
\bibliography{refs}
\end{document}